\pdfoutput=1
\pdftrailerid{}
\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{microtype}
\usepackage{tabularx}
\usepackage{flafter}
\usepackage{placeins}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\AddToHook{env/theorem/before}{\FloatBarrier}
\AddToHook{env/lemma/before}{\FloatBarrier}
\AddToHook{env/proposition/before}{\FloatBarrier}
\AddToHook{env/corollary/before}{\FloatBarrier}
\AddToHook{env/thebibliography/before}{\FloatBarrier}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[dvipsnames]{xcolor}
\definecolor{figaxis}{HTML}{000000}      %
\definecolor{figcert}{HTML}{004488}      %
\definecolor{figdist}{HTML}{BB5566}      %
\definecolor{figsym}{HTML}{DDAA33}       %
\definecolor{figcontext}{HTML}{8C8C8C}   %
\definecolor{figundecided}{HTML}{D9D9D9} %
\tikzset{
 trust proved/.style={draw=figcert,line width=1pt,fill=figcert!30},
 trust checked/.style={draw=figcert,line width=0.5pt,fill=figcert!10},
 trust audited/.style={draw=black,line width=0.5pt,fill=figcontext!18},
 trust assumed/.style={draw=black,line width=0.5pt,dashed,fill=white},
 figarrow/.style={-{Latex[length=1.6mm]},line width=0.5pt}}
\usepackage[colorlinks=true,linkcolor=BrickRed,citecolor=RoyalBlue,urlcolor=RoyalBlue]{hyperref}
\hypersetup{
  pdftitle={Certificates of Absence: Validated Converse KAM for Flux Surfaces in Coil-Defined Fields},
  pdfauthor={Aapo Lipponen},
  pdfsubject={Validated numerics for magnetic field-line flows}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Res}{\mathrm{Res}}       %
\providecommand{\recid}[1]{\textup{[#1]}}
\expandafter\def\csname recnameD1\endcsname{Tore Supra current box}
\expandafter\def\csname recnameD2\endcsname{standard point}
\expandafter\def\csname recnameD3\endcsname{standard current box}
\expandafter\def\csname recnameD4\endcsname{outward axis}
\expandafter\def\csname recnameD5\endcsname{outward conefield point}
\expandafter\def\csname recnameD6\endcsname{small conefield box}
\expandafter\def\csname recnameD7\endcsname{conefield box}
\expandafter\def\csname recnameD8\endcsname{outward symmetrised point}
\expandafter\def\csname recnameD9\endcsname{narrow symmetrised interval}
\expandafter\def\csname recnameD10\endcsname{symmetrised interval}
\expandafter\def\csname recnameD11\endcsname{distributed-file intervals}
\expandafter\def\csname recnameD12\endcsname{outward controls}
\expandafter\def\csname recnameM1\endcsname{calibration}
\expandafter\def\csname recnameV1\endcsname{verification bundle}
\providecommand{\recname}[1]{\csname recname#1\endcsname}
\providecommand{\record}[1]{\recname{#1}~\recid{#1}}

\newif\ifregionclaimready
\regionclaimreadytrue

\providecommand{\SymRegionLo}{6.278350152607}
\providecommand{\SymRegionHi}{6.278350172606}
\providecommand{\SymRegionHalfWidth}{10^{-8}}
\providecommand{\SymRegionLength}{2\mathbin{\times}10^{-8}}
\providecommand{\SymRegionTransit}{3.1284458}

\newif\ifboxclaimready
\boxclaimreadytrue

\providecommand{\BoxRecord}{\record{D7}}
\providecommand{\BoxRLo}{6.278350157607}
\providecommand{\BoxRHi}{6.278350167606}
\providecommand{\BoxZLo}{-5\mathbin{\times}10^{-9}}
\providecommand{\BoxZHi}{5\mathbin{\times}10^{-9}}
\providecommand{\BoxHalfWidthR}{5\mathbin{\times}10^{-9}}
\providecommand{\BoxHalfWidthZ}{5\mathbin{\times}10^{-9}}
\providecommand{\BoxArea}{10^{-16}}
\providecommand{\BoxHorizon}{3.1401}
\providecommand{\BoxDeterminant}{0.009388}

\usepackage{pdfpages}
\begin{document}

\title[Validated converse KAM for field lines]{Certificates of Absence:
Validated Converse KAM for Flux Surfaces in Coil-Defined Fields}

\author{Aapo Lipponen}
\address{Independent researcher, Finland}
\email{aapo.lipponen@gmail.com}
\begin{abstract}
Flux surfaces are invariant tori of a divergence-free magnetic field-line flow
in three dimensions. We give validated exclusions of $C^1$ tori that are radial graphs
about a specified reference curve. For the distributed $70$-coil Wendelstein 7-X
(W7-X) filament model in the outward-shifted configuration, a symmetry-free
conefield certificate excludes such tori about the validated magnetic axis from a
nominal $10$\,nm $\times$ $10$\,nm rectangle in a mid-radius resonant island chain.
On an exactly symmetrised outward model, a separate certificate excludes graphs
defined relative to that model's validated axis through a $20$\,nm symmetry-line
interval. On the symmetrised standard model, a point is certified, and the exclusion at that
point holds for every current vector in a restricted five-current box of relative
half-width $10^{-8}$, relative to a fixed fitted reference curve. An interval-jet
Biot--Savart kernel and a Lohner integrator enclose the flow and its tangent;
an independent exact-rational checker verifies the witness inequalities.
Lean~4 verifies abstract converse-KAM implications, radial-graph transversality
and finite conefield algebra, but not the enclosure implementation, the conefield
geometric theorem or its identification with the coil field. These local exclusions
concern the stated vacuum filament models, not macroscopic island boundaries or
engineering current tolerances.
\end{abstract}

\maketitle
\enlargethispage{2pt}
\section{Introduction}
\label{sec:intro}
\subsection{The problem and the principal result}
\label{sec:problem}

Field-line plots suggest where magnetic flux surfaces break into islands and chaotic
layers, but they cannot show that a surface is absent. This paper shows that a finite
validated computation from stellarator coil data can do so for a specified class of
surfaces: it produces inequalities whose satisfaction rules out every surface of the class
through a chosen set.

Our principal result concerns a nominal $10$\,nm $\times$ $10$\,nm rectangle inside the
mid-radius $5/5$ resonant island chain of the outward-shifted Wendelstein 7-X
(W7-X) filament model: no $C^1$ invariant
torus that is a radial graph about the validated magnetic axis passes through any point of the
rectangle or of its orbit. The certificate uses the distributed $70$-coil file and requires no
reversing symmetry. Its area, $\BoxArea$\,m$^2$, is set by computational cost; the island itself is
millimetre-scale, and its boundary is not located here. The achievement is a uniform
computer-assisted exclusion from coil-defined ODEs, not a practically sized map of absent surfaces.

We use cylindrical coordinates $(R,\varphi,Z)$: distance from the device's vertical
axis, toroidal angle and height. A poloidal section is a plane $\varphi=\mathrm{constant}$,
with coordinates $(R,Z)$. A closed reference curve
$a(\varphi)=(R_a(\varphi),Z_a(\varphi))$ supplies a moving centre in these sections.
Writing $R-R_a=r\cos\vartheta$, $Z-Z_a=r\sin\vartheta$ defines local polar coordinates.
The excluded \emph{radial-graph tori} have $r=f(\vartheta,\varphi)>0$ with $f$ of class
$C^1$: each section meets every ray from the reference exactly once.
A \emph{validated axis} here means a locally unique periodic field line, located in an interval-Newton box centred on the numerically located magnetic axis; uniqueness is not global. Converse KAM tests how the linearised flow
transports possible tangent directions to such a surface. If validated bounds leave no
admissible direction, no surface of the class can pass through the initial point. Failure to
certify is inconclusive. Establishing that surfaces persist nearby requires a separate
existence argument.

\subsection{Results and contributions}
\label{sec:new}

Table~\ref{tab:results} separates the three W7-X results by model and criterion.
The \emph{distributed} model uses the coil file as supplied. The \emph{symmetrised} model
constructs exact mirror partners for the coils, allowing a criterion that requires exact
reversibility. Both outward results use their own model's validated magnetic axis; the standard
result uses a single fixed fitted reference curve, including throughout its current box.

\begin{table}[htbp]
\caption{Principal W7-X exclusions. Sizes are nominal; \S\ref{sec:w7xresults} gives decimal bounds and witness data, and the
cited release records contain the exact endpoints. Every conclusion concerns $C^1$ radial graphs about the
reference curve specified in the text.}
\label{tab:results}
\centering\small
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\textwidth}{@{}YYYYl@{}}
\toprule
Model & Criterion & Certified set & Reference curve & Record \\
\midrule
Outward, distributed & Conefield & $10$\,nm $\times$ $10$\,nm rectangle & Validated axis of this model & \recid{D7} \\
\addlinespace[3pt]
Outward, symmetrised & Reversible & $20$\,nm interval & Validated axis of this model & \recid{D10} \\
\addlinespace[3pt]
Standard, symmetrised & Reversible & Point; five-current box, relative half-width $10^{-8}$ & Fixed fitted curve & \mbox{\recid{D2}--\recid{D3}} \\
\bottomrule
\end{tabularx}
\end{table}

The mathematical contribution is validated converse KAM for a continuous-time flow
evaluated directly from coil geometry. Section coordinates about a recorded reference curve remove the need for
a global flux function (Theorem~\ref{lem:coilcrit}).

Numerically, a Lohner integrator and an interval-jet
Biot--Savart kernel enclose the flow and its tangent (\S\ref{sec:implementation}). The same
machinery carries initial sets and fixed parameter intervals, yielding one conclusion for
every member (\S\ref{sec:family}).

The applications comprise the W7-X exclusions in Table~\ref{tab:results} and a reduced
spectral-field example with a rigorously bounded truncation tail (Supplement S6.2). Section~\ref{sec:scope} states how
the numerical enclosures, independent checks and formal proofs support these conclusions.

\subsection{Prior work}
\label{sec:prior}

\emph{Maps.} For twist maps, converse KAM already has rigorous computer implementations and
parameter-family certification. MacKay and Percival \cite{MP1985} developed interval-arithmetic criteria for
rotational invariant circles of twist maps, including a conefield formulation. Muldoon
\cite{Muldoon1989} treated interval parameters in extended phase space. Stark
\cite{Stark1988} proved robustness and exhaustiveness under restrictions on the map and its
net flux, without a finite computation bound; no corresponding exhaustiveness result is known
for three-dimensional flows. For the standard map, rigorous non-existence
\cite{Jungreis1991} and persistence \cite{FHL2017} closely bracket the transition.

\emph{Flows.} MacKay \cite{MacKay1989} set out the programme of supplying rigorous trajectory
and tangent bounds, demonstrating it by hand for a closed-form Hamiltonian. Rigorous
non-existence for flows also exists without interval arithmetic, for geodesic flows on tori
with large bumps, an idea of Bangert \cite[\S9]{Bangert1988} rediscovered for plasmas by
Kaiser and Salat \cite{KS1994} (see \cite{MacKayPJ2025}). MacKay's later
criterion \cite{MacKay2018} excludes invariant surfaces transverse to a chosen direction
field, and Mart\'inez-del-R\'io and MacKay \cite{MdRM2025} supply the symmetry-free conefield
theorem used here. Applications of these criteria so far use floating-point integration: they
study the choice of direction field \cite{DM2021}, magnetic field lines \cite{KMM2023} and the
restricted three-body problem \cite{KMS2022}. On the existence side, Valvo and Locatelli \cite{VL2022} apply validated a posteriori
KAM methods to a field-line model.

\emph{The gap.} Validated exclusion for vector fields defined by realistic coil geometry requires
flow and tangent enclosures computed directly from realistic coil data; that is what this
paper supplies. Existing stellarator tools answer related but different questions.
Coil-tolerance studies use
shape gradients \cite{LP2018}, stochastic optimisation \cite{Lobsien2018}, Hessian rankings
\cite{Zhu2018,Zhu2019}, current sampling \cite{Davies2026} and adjoint island sensitivities
\cite{GLP2021}; coil currents can also enlarge the edge islands substantially \cite{Davies2026b}. Fast diagnostics such as weighted Birkhoff averages \cite{DM2023,RB2024},
alignment indices \cite{Moges2024}, turnstile fluxes \cite{Smiet2025} and persistent homology
\cite{Bohlsen2025} locate candidate regions at much lower cost. Validated exclusion
complements them with a finite sufficient test whose numerical error is controlled.

\subsection{Scope of verification}
\label{sec:scope}

An audited, outward-rounded interval implementation encloses the flow and its
tangent; an independent exact-rational checker checks the finite inequalities;
and a mathematical criterion supplies non-existence (Figure~\ref{fig:pipeline}).
The local justification uses only the hypothetical torus's tangent planes along
the certified finite segment (\S\ref{sec:coilcrit}). Lean~4 proves the abstract
general-point and reversible implications, radial-graph transversality and finite
conefield algebra under explicit enclosure and field/flow/torus hypotheses. The
conefield implication proved below, coil-field identification and checker-to-predicate
correspondence remain outside Lean. Supplement S7.11 records the formal inventory
and the formalisation's stronger, complete-flow hypothesis. No W7-X enclosure has
been reproduced by a second validated integrator: the coil enclosures rest on one
implementation, cross-checked by GPU/host identity and Arb spot checks; the
exact-rational checker verifies witness algebra, not the enclosures.

Bracketed identifiers such as \recid{D7} name data records in the archived package; Supplement S4 and the
package manifest identify their files and SHA-256 digests. Throughout, $[\,\cdot\,,\cdot\,]$
denotes a validated enclosure. Floating-point ranges are written ``from $a$ to $b$'' and
labelled as such.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 font=\small,
 box/.style={rounded corners=1.6pt,align=center,inner sep=4pt,
 text width=33mm,minimum height=12mm},
 key/.style={minimum width=5mm,minimum height=3.2mm,inner sep=0pt,rounded corners=1pt},
 keytext/.style={anchor=west,inner sep=0pt,align=left,font=\footnotesize}]
\node[box,trust audited] (coils) {coil data and\\ interval-jet field};
\node[box,trust audited,right=6mm of coils] (flow) {audited flow and\\ tangent enclosures};
\node[box,trust checked,right=6mm of flow] (check) {independent exact-\\ rational checker};
\node[box,trust proved,below=11mm of check] (pred) {abstract Lean\\ acceptance predicate};
\node[box,trust proved,left=6mm of pred] (thm) {Lean-verified\\ finite implication};
\node[box,trust assumed,left=6mm of thm] (geo) {field identification\\ and geometric proof};
\draw[figarrow] (coils)--(flow);
\draw[figarrow] (flow)--(check);
\draw[figarrow,dashed] (check)--node[left,align=right,font=\footnotesize]
 {correspondence\\ not proved}(pred);
\draw[figarrow] (pred)--(thm);
\draw[figarrow,dashed] (geo)--(thm);
\node[key,trust proved,below=7mm of geo.south west,anchor=north west] (k1) {};
\node[keytext,right=1.5mm of k1] (t1) {Lean-proved};
\node[key,trust checked,right=3.2mm of t1] (k2) {};
\node[keytext,right=1.5mm of k2] (t2) {exactly checked};
\node[key,trust audited,right=3.2mm of t2] (k3) {};
\node[keytext,right=1.5mm of k3] (t3) {audited code};
\node[key,trust assumed,right=3.2mm of t3] (k4) {};
\node[keytext,right=1.5mm of k4] (t4) {assumed or external};
\end{tikzpicture}
\caption{What is proved and what is trusted in a certificate. Boxes are filled by trust
level: audited interval code produces the enclosures and finite inequalities; the independent
exact-rational checker re-verifies the witness algebra exactly; Lean proves the abstract
implications under explicit hypotheses; the field identification and the geometric proof are
external to Lean. Dashed arrows mark steps that are assumed, not proved: the executable
checker has no proved equivalence to the Lean predicate. Enclosure soundness is assumed by
the checker and by Lean throughout.}
\label{fig:pipeline}
\end{figure}

\section{The criterion, and what a certificate means}
\label{sec:criterion}

\subsection{Geometry and reference curves}
\label{sec:class}\label{sec:refcurve}

\paragraph{Constructing the section chart.} At each $\varphi$, translate the section origin
to the recorded curve and write
\[
 R=R_a(\varphi)+r\cos\vartheta,\qquad
 Z=Z_a(\varphi)+r\sin\vartheta,\qquad \psi=r^2/2.
\]
This chart is regular for $r>0$, with angular coordinates understood locally modulo
$2\pi$. Here $\psi$ measures distance from the reference curve; it is unrelated to any flux function
of the field.
A positive radial graph is $r=f(\vartheta,\varphi)>0$; its section tangent is
$f_\vartheta e_r+f e_\vartheta$, whereas $\xi=r e_r$. Their section determinant is
$r f=f^2>0$ on the graph, proving transversality without assuming that the reference curve
is a field line. Using a validated axis fixes a physically distinguished reference; using
a fitted curve defines a different, explicitly recorded graph class.
Noncircular or elongated sections can satisfy the radial-graph condition. Surfaces with folds that give multiple
intersections, island surfaces surrounding a separate elliptic periodic point (an O-point), and other
topologies are outside the class, and a certificate says nothing about whether
they exist.

\begin{figure}[htbp]
\centering
\includegraphics{fig/fig2a_domain}\hfill
\begin{tikzpicture}[>=Latex,font=\small,x=1cm,y=1cm]
\node[anchor=north west,inner sep=0pt] at (-1.75,2.3) {(b)};
\draw[->,figcontext] (-1.65,0)--(2.9,0) node[above left,inner sep=2pt,black] {$R-R_a$};
\draw[->,figcontext] (0,-1.45)--(0,1.75) node[left,black] {$Z-Z_a$};
\draw[line width=1.1pt,smooth,domain=0:360,samples=121,variable=\a]
 plot ({(1.15+0.14*cos(3*\a))*cos(\a)}, {(1.15+0.14*cos(3*\a))*sin(\a)});
\fill (0,0) circle (1.5pt) node[below left,inner sep=2pt] {$a(\varphi_0)$};
\draw[figarrow] (0,0)--(0.74317,0.74317) node[midway,above left,inner sep=1pt] {$r$};
\draw[figarrow] (0.4,0) arc[start angle=0,end angle=45,radius=0.4];
\node at (0.6,0.24) {$\vartheta$};
\draw[dashed,line width=0.7pt] (1.72,-0.72) ellipse (0.26 and 0.36);
\fill (1.72,-0.72) circle (1pt);
\node[anchor=north,align=center,inner sep=1pt] at (1.72,-1.18) {island-centred curve:\\ outside the class};
\node[anchor=south west,align=left,inner sep=1pt] at (0.75,1.3) {radial graph\\ $r=f(\vartheta,\varphi)$};
\end{tikzpicture}
\caption{The coordinates and the class of tori that a certificate excludes (schematic, not
to scale). (a) A toroidal domain cut open at the section plane $\varphi=\varphi_0$: the
closed reference curve $a(\varphi)$ (dashed) pierces the cut face at $a(\varphi_0)$; $R$ is
the distance of that point from the $Z$ axis, $\varphi$ the toroidal angle from the dashed
ray $\varphi=0$, and $(r,\vartheta)$ are polar coordinates about $a(\varphi_0)$ in the
section. (b) One section. A positive $C^1$
radial graph meets each ray once; the radial direction $\xi=r e_r$ is transverse
to it. A small island-centred curve (dashed) does not enclose the reference and is outside
this class. Neither drawn curve is asserted to be invariant.}
\label{fig:sectiongeometry}
\end{figure}

Changing the reference changes the graph class; Theorem~\ref{lem:coilcrit} requires an
$C^1$ closed curve, not a magnetic axis; the fitted and validated curves used here are analytic. The certificates use stellarator-symmetric Fourier fits
with 48 harmonics for the standard configuration and 24 for the outward configuration;
the floating-point fit residuals are below $9\times10^{-8}$\,m (Supplement S1.2).
The standard results retain this fixed \emph{fitted curve}.

The outward results use each model's own \emph{validated axis}. An interval-Newton
calculation proves a full-$2\pi$ periodic orbit, unique within a box of half-width
$2\times10^{-7}$\,m (\S\ref{sec:audit}). Uniqueness is local to that box; the name ``axis''
records the choice of Newton box centred on the floating-point axis, not a continuation calculation. For the symmetrised model,
exact reversibility and local uniqueness also prove that this orbit is symmetric.

\begin{table}[htbp]
\caption{Notation used in the criterion and its coil implementation. The spectral
coordinate $\psi$ is a flux coordinate; its coil counterpart is defined geometrically.}
\label{tab:notation}
\centering\small
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\textwidth}{@{}lY@{}}
\toprule
Symbol & Meaning \\
\midrule
$B$, $B_\varphi$ & Magnetic field and its physical toroidal component; $B^\varphi=B_\varphi/R$. \\
$V$, $\varphi$ & Field normalised to toroidal-angle time, $V=RB/B_\varphi$; $V^\varphi=1$. \\
$(R_a,Z_a)$ & Recorded reference curve; a validated magnetic axis only where stated. \\
$\psi$, $\vartheta$ & Coil section coordinates: half the squared reference distance and its polar angle. \\
$\xi$ & Direction transverse to the excluded torus class; radial about the reference in the coil chart. \\
$\eta$ & Transported displacement satisfying the variational equation; its initial direction depends on the criterion. \\
$\beta$, $\lambda$ & Flux two-form and auxiliary coorientation one-form; their scalar tests appear below. \\
$\varepsilon$, $[\,\cdot\,,\cdot\,]$ & Fixed parameter vector and validated enclosure, respectively. \\
\bottomrule
\end{tabularx}
\end{table}

The field-line flow uses toroidal angle $\varphi$ as time, with $V^\varphi=1$.
One \emph{transit} is an advance of $2\pi$. The spectral single-displacement system
has state $(\psi,\vartheta,\eta^\psi,\eta^\vartheta)$; the reversible coil runs
instead integrate $(R,Z,\eta_R,\eta_Z)$. Conefield runs carry both section tangent
columns: mathematically two state coordinates and four tangent components,
implemented as two four-dimensional coil systems advanced in lockstep.

\subsection{The criterion for a field given as coils}
\label{sec:coilcrit}

The construction needs no known global flux function. Its right-hand side is a sum
over thousands of filament segments, evaluated with validated interval arithmetic
in \S\ref{sec:coilrhs}. The suspension adjoins the periodic time coordinate
$\varphi$ to the section state: in the order $(R,\varphi,Z)$ its vector field is
$(V^R,1,V^Z)$.

Let $B$ be a smooth divergence-free field with $B_\varphi \neq 0$ on an open set $U\subset\{R>0\}$ of the
suspended space, so that field lines in $U$ obey
$\mathrm{d}R/\mathrm{d}\varphi = R B_R / B_\varphi$,
$\mathrm{d}Z/\mathrm{d}\varphi = R B_Z / B_\varphi$ with $\varphi$ as time. Let
$(R_a(\varphi), Z_a(\varphi))$ be \emph{any} $C^1$ closed reference curve, and set
$\psi = \tfrac12[(R-R_a)^2 + (Z-Z_a)^2]$ and choose the section-radial
direction field
$\xi = \nabla_{R,Z}\psi=(R-R_a)\,\partial_R+(Z-Z_a)\,\partial_Z$, with zero
toroidal component. Write $B_\varphi$ for the physical toroidal component of $B$, so that the contravariant
component in the coordinates $(R,\varphi,Z)$ is $B^\varphi = B_\varphi / R$. With
$\varphi$ as time the invariant section density is $\mu = R B^\varphi = B_\varphi$,
and set $\beta$ to the flux form with this fixed section orientation. The section
coorientation extends to the suspension as
$\mathrm d_{R,Z}\psi-\mathrm d_{R,Z}\psi(V)\,\mathrm d\varphi$; it annihilates
$(V^R,1,V^Z)$ and is positive on $\xi$ away from the reference.

\begin{theorem}[general-point and reversible criteria in section coordinates;
{\cite[Theorems 3.1 and 3.2]{KMM2023}}]
\label{lem:coilcrit}\label{thm:criterion}
For the field and $C^1$ reference curve just defined, work away from $\xi=0$ and
suppose the exact orbit and tangent passage maps exist on the finite segment used.
For a section displacement $\eta$ the flux and coorientation tests are
\begin{equation}
\beta(\eta,\xi)=B_\varphi[\eta_R(Z-Z_a)-\eta_Z(R-R_a)],
\label{eq:coilbeta}
\end{equation}
\begin{equation}
\lambda(\eta)=\eta_R(R-R_a)+\eta_Z(Z-Z_a).
\label{eq:coillambda}
\end{equation}
For a displacement with a flow component, these formulas apply to its section
representative; both forms annihilate the flow direction.
Either of the following exact-flow conditions excludes every $C^1$ invariant
radial-graph torus about the reference through $s_0$ or any point of its orbit.

\emph{General-point criterion.} Start the transported displacement at
$\eta(0)=c\xi(s_0)+dB(s_0)$, with $c>0$. The scalar $\beta(\eta,\xi)$ has a strict sign change on a segment on whose whole bracketing window $\lambda(\eta)<0$.

\emph{Reversible (symmetry-line) criterion.} The field obeys
$B(\sigma x)=-D\sigma B(x)$ for $\sigma(R,\varphi,Z)=(R,-\varphi,-Z)$,
and the reference satisfies $R_a(-\varphi)=R_a(\varphi)$,
$Z_a(-\varphi)=-Z_a(\varphi)$, so $\xi(\sigma x)=D\sigma\xi(x)$.
The initial point lies on the fixed line, $\eta(0)$ is antisymmetric under
$\sigma$ and independent of $B(s_0)$, and $\beta(\eta,\xi)$ has a strict sign change at
positive time. No $\lambda$ condition is needed. The guard $B_\varphi\ne0$
holds on the tested segment and its reflection; the identity
$B_\varphi\circ\sigma=B_\varphi$ carries the guard to the latter.
\end{theorem}

\begin{proof}
The cylindrical volume form is
$\Omega=R\,\mathrm dR\wedge\mathrm d\varphi\wedge\mathrm dZ$.
The restriction of $\iota_B\Omega$ to a section has coefficient $-B_\varphi$;
we use its negative for $\beta$ in \eqref{eq:coilbeta}. Divergence-freeness gives
\[
\partial_\varphi B_\varphi+\partial_R(B_\varphi V^R)
 +\partial_Z(B_\varphi V^Z)=0,
\]
so the section passage maps transport this form, with no extra factor of $R$.
The stated extension of $\lambda$ annihilates $B$ and has
$\lambda(\xi)=|\xi|^2>0$.

Suppose a $C^1$ invariant radial graph passes through $s_0$. Its tangent planes
have a continuous coorientation $\nu$ with $\nu(\xi)>0$; invariance transports
these planes along the finite segment. In the general-point case,
$\nu(\eta(0))>0$, and invertibility of the tangent maps prevents a transported
nontangent vector from becoming tangent. Thus $\nu(\eta)>0$ throughout.
At the zero supplied by the sign change, the kernel of $\beta$ is the field
direction, so $\eta=c_t\xi+d_tB$. Since $\lambda(\eta)<0$, one has $c_t<0$,
contradicting $\nu(\eta)=c_t\nu(\xi)>0$.

In the reversible case, reflection relates the tangent vectors at the positive
zero time $t_*$ and its negative: if $\eta(t_*)=c_t\xi+d_tB$, then
$\eta(-t_*)=-c_t\xi+d_tB$. Independence of $\eta(0)$ and $B(s_0)$, preserved
by the tangent maps, gives $c_t\ne0$. A tangent initial vector would remain
tangent, already contradicting this expression and transversality. Otherwise
$\nu(\eta)$ cannot vanish, yet its values at the two ends have opposite signs.
This is the required contradiction. Only $C^1$ regularity of the reference,
not analyticity, enters the direction field and coorientation argument.
\end{proof}

Validated enclosures supply these exact-flow inequalities; they are not
additional hypotheses of the geometric criterion.

Two remarks on the $\varphi$-dependence. The subscript in $\nabla_{R,Z}$ is
essential: $\xi$ is the radial direction within each poloidal section, with coefficients
depending on $\varphi$; it is not the full three-dimensional gradient of $\psi$. This is
exactly the direction transverse to radial graphs about the moving curve. And since $\xi$ vanishes on the reference curve itself, $\beta$ carries information only away
from it: the working annulus excludes the curve, and every certified orbit here stays
bounded away from it (for the W7-X probes, about $0.3$\,m).

\paragraph{Where $B_\varphi \neq 0$ is needed.} The contradiction is derived on a \emph{finite
orbit segment} of the probe: an invariant torus through the probe contains the segment, and
only its tangent plane along the segment is used, whatever the torus does elsewhere. So the
criterion requires $B_\varphi \neq 0$ only on a neighbourhood of the certified segment, which
is the domain guard the runs enforce: one strict sign of $B_\varphi$ on every step's a-priori
enclosure, covering all intermediate times. The usual hypothesis on a whole annulus is
stronger than needed. If a step box cannot exclude zero from a filament-distance
denominator, the interval kernel raises a failure flag; the coil drivers reject
that step and halve its length rather than accept an enclosure across a filament.
Supplement S7.9 gives this finite-segment argument; it is not formalised (\S\ref{sec:scope}).

\subsection{The symmetry-free conefield criterion}
\label{sec:conefield}
 The criterion transports both tangent columns, the images of
$\partial_R$ and $\partial_Z$ at $s_0$, in both time directions. For the displacement
$\eta_v$ started at $\eta_v(0) = v$, a combination of the two columns, put
$\widehat\alpha_t(v) = -\beta(\eta_v(t),\xi)/\lvert B_\varphi\rvert$, that is
$-\operatorname{sgn}(B_\varphi)$ times the bracket of \eqref{eq:coilbeta} (the omitted
factor $\lvert B_\varphi\rvert$ is positive), and let $a_t = \widehat\alpha_t(\xi_0)$ and $b_t = \widehat\alpha_t(\xi_0^\perp)$, where
$\xi_0 = \xi(s_0)$ and $\xi_0^\perp$ is $\xi_0$ turned through a right angle in the sense fixed by
the sign of $B_\varphi$. A candidate section tangent line transverse to $\xi_0$
can be written as $\operatorname{span}(\xi_0^\perp-\varsigma\xi_0)$; thus $\varsigma$
parametrises the possible tangent line, not a spatial coordinate. A slope $\varsigma$ is \emph{admissible} if $\varsigma\,a_t \le b_t$
at every time $t$ of either direction. The times at which $a_t$ has a certified sign form two
families, $T_+$ ($a_t > 0$, where the inequality bounds $\varsigma$ above) and $T_-$
($a_t < 0$, where it bounds $\varsigma$ below). Two times $t_\pm \in T_\pm$ with
$b_+a_- - b_-a_+ > 0$, where $a_\pm = a_{t_\pm}$ and $b_\pm = b_{t_\pm}$, prove that no
admissible slope exists: the cone is empty. The two times with their enclosures form the
certificate's \emph{witness}. The test is division-free, and its acceptance
predicate is formalised in Lean. That a torus of the class through $s_0$ yields an
admissible slope is the geometric content of the following criterion; we give its
finite-segment proof in the setting used here.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small,x=0.8cm,y=1cm]
\draw[->,figcontext] (0.6,0)--(10.3,0) node[right,black] {$\varsigma$};
\node[anchor=east,align=right] at (0.45,0.6) {earlier\\ constraints};
\draw[line width=3pt,figcert!45] (2,0.6)--(8,0.6);
\draw[figarrow] (2,0.6)--(3,0.6);
\draw[figarrow] (8,0.6)--(7,0.6);
\draw (2,0.42)--(2,0.78); \draw (8,0.42)--(8,0.78);
\node[above,figcert] at (5,0.68) {admissible slopes};
\node[anchor=east,align=right] at (0.45,-0.7) {witness\\ constraints};
\draw[figarrow] (4,-0.7)--(2.9,-0.7);
\draw (4,-0.88)--(4,-0.52);
\draw[figarrow] (6,-0.7)--(7.1,-0.7);
\draw (6,-0.88)--(6,-0.52);
\node[below,align=center] at (2.9,-0.95) {upper bound $b_+/a_+$\\ ($a_+>0$)};
\node[below,align=center] at (7.1,-0.95) {lower bound $b_-/a_-$\\ ($a_-<0$)};
\node at (5,-0.7) {$\varnothing$};
\end{tikzpicture}
\caption{How a witness empties the cone of admissible slopes (schematic). Each signed step
bounds the same candidate tangent slope $\varsigma$. Intersecting more constraints shrinks the
interval of admissible slopes (blue); the witness upper bound lies below the witness lower
bound, leaving no admissible slope. Positions are illustrative, not numerical data.}
\label{fig:slopes}
\end{figure}

\begin{theorem}[conefield criterion; {\cite[Theorem 3.1]{MdRM2025}}]
\label{thm:conefield}
Let $B$ be a $C^1$ field with $B_\varphi\ne0$ on a domain, and let $\Phi_t$ be
the local flow of the suspended field $V=RB/B_\varphi$, with $V^\varphi=1$,
along an orbit $x(t)$, defined for
$t\in[-\tau,\tau]$. Let $\xi$ be a $C^1$ direction field and $h$ an auxiliary
section field, with $\Omega(h,\xi,B)>0$ for a volume form $\Omega$.
Put $\xi_0=\xi(x_0)$, $h_0=h(x_0)$ and
\[
 \alpha_t(v)=\Omega_{x(t)}\bigl(\xi(x(t)),B(x(t)),D\Phi_t v\bigr),
 \qquad q_t=\frac{\alpha_t(h_0)}{\alpha_t(\xi_0)}
\]
where the denominator is nonzero. If there are times $t_\pm$ with
$\pm\alpha_{t_\pm}(\xi_0)>0$ and $q_{t_+}\le q_{t_-}$, then no $C^1$
invariant torus transverse to $\xi$ passes through $x_0$.
\end{theorem}

\begin{proof}
Suppose such a torus $T$ passes through $x_0$. Its tangent plane contains
$B(x_0)$. Since $\Omega(h_0,\xi_0,B(x_0))>0$, this plane meets
$\operatorname{span}\{h_0,\xi_0\}$ in a line, not in $\operatorname{span}\{\xi_0\}$
by transversality. Hence the line is spanned by
$u=h_0-s_*\xi_0$ for a unique $s_*$. The same nonzero volume determinant
shows that $u$ is independent of $B(x_0)$.

Invariance puts the existing finite orbit segment in $T$, and
$D\Phi_t u$ in its tangent plane. The tangent maps are invertible and carry the
field direction to the field direction: indeed $V=RB/B_\varphi$ and
$D\Phi_t V(x_0)=V(x(t))$. Thus $B(x(t))$ and $D\Phi_t u$ remain independent
and span that plane. The value
$\alpha_t(u)=\Omega(\xi,B,D\Phi_t u)$ can vanish only if $\xi(x(t))$ lies in
the same plane, contrary to transversality. It is continuous and nowhere zero
on $[-\tau,\tau]$. At zero, $\alpha_0(\xi_0)=0$ and the cyclic permutation gives
$\alpha_0(u)=\Omega(\xi_0,B(x_0),h_0)=\Omega(h_0,\xi_0,B(x_0))>0$.
Consequently
\[
 \alpha_t(h_0)-s_*\alpha_t(\xi_0)>0
 \quad\hbox{for all }t\in[-\tau,\tau].
\]
The positive and negative denominator cases give respectively $s_*<q_t$ and
$s_*>q_t$. At the two witness times these require
$q_{t_-}<s_*<q_{t_+}$, contradicting $q_{t_+}\le q_{t_-}$.
\end{proof}

The volume form is used only to define $\alpha$ and its orientation; this local
argument does not require volume preservation. The coil application remains
divergence-free, as required for the flux-form identities above. No completeness
outside the stated finite segment is assumed. Its hypotheses are met as follows.
\begin{enumerate}
\item \emph{Field and time.} $B$ is the filament field, analytic and divergence-free on the coil-free
working domain. The runs use $\varphi$ as time; the resulting change of passage time adds to the
transported vector only a multiple of $B$, which the covector $\iota_B\iota_\xi\Omega$ annihilates, so the pulled-back
covector is unchanged. The domain guard $B_\varphi \ne 0$ on every step justifies the
reparametrisation, and backward time integrates $-V$, not reversed currents.
\item \emph{Direction and horizontal fields.} $\xi$ is the section-radial field of
Theorem~\ref{lem:coilcrit}, analytic away from the reference curve, from which every run stays
bounded away. $h$ is $\xi$ turned through a right angle in the
section with the sense set by $\operatorname{sgn} B_\varphi$, with $h(x_0)=\xi_0^\perp$, which gives
$\Omega(h,\xi,B) = \lvert B_\varphi\rvert\,\lvert\xi\rvert^2 > 0$.
\item \emph{Torus class.} A $C^1$ radial graph about the reference curve is transverse to $\xi$
(the local computation is proved in Lean, \S\ref{sec:class}), so the theorem excludes the
$C^1$ members of the radial-graph class; the Lipschitz extension of \cite[\S5]{MdRM2025} is not
used.
\item \emph{Inequalities and orientation.} With the section orientation of
\eqref{eq:coilbeta}, $\widehat\alpha_t=\alpha_t/|B_\varphi(x(t))|$.
Taking $h=\operatorname{sgn}(B_\varphi)(-\xi_Z,\xi_R)$ in section coordinates gives
$a_0=0$ and $b_0=|\xi_0|^2>0$. This initial positivity fixes the positive,
rather than negative, rescaling. With $a_t=\widehat\alpha_t(\xi_0)$ and
$b_t=\widehat\alpha_t(h_0)$, the witness's $b_+a_- - b_-a_+ > 0$ is $q_{t_+} < q_{t_-}$, strictly
stronger than the theorem requires.
\end{enumerate}
Lean uses \texttt{ConeCriterionInput} as a hypothesis (``a torus through $s_0$ yields
an admissible slope'') and proves the finite implication from it. Both conefield results below
rest on Theorem~\ref{thm:conefield}.

\subsection{The general-point and reversible alternatives}
\label{sec:reversor}

The reversible criterion requires exact reversibility under
$\sigma(R,\varphi,Z)=(R,-\varphi,-Z)$. Neither distributed coil file has this property.
We therefore use two routes: the symmetry-free conefield criterion on the distributed
outward model, and the reversible criterion on models whose mirror coils are generated exactly.
Symmetrisation changes the model; its construction and segment-level audit are given in
Supplement S7.5. The reversible runs cannot instead be read as general-point certificates,
because their initial tangent $\partial_Z$ is not the required radial tangent; the same
supplement gives an explicit counterexample.

The corresponding symmetry-line runs on the distributed outward file (\recid{D11}, Table~S6)
satisfy every recorded inequality, including against the validated axis, but establish no
exclusion: the
criterion they use requires exact reversibility, which that file lacks.

Here $\beta(\eta,\xi)$ is the invariant $2$-form of the flow evaluated on the transported
displacement and the direction field. The auxiliary $1$-form $\lambda$ satisfies
$\lambda(B)=0$ and $\lambda(\xi)>0$; for $\xi=\nabla\psi$ one may take
$\lambda=\mathrm{d}\psi-kB^\flat$, with $k=B\cdot\nabla\psi/|B|^2$ (\cite{KMM2023}, \S3.2).
The reversor $\sigma(R,\varphi,Z)=(R,-\varphi,-Z)$ reverses the field-line flow;
its fixed line on the initial section $\varphi=0$ is $Z=0$.

Every reversible coil certificate here uses $\eta(0) = \partial_Z$, which is
antisymmetric under $(R,\varphi,Z) \mapsto (R,-\varphi,-Z)$ and is \emph{not} the radial
$\xi(s_0)$. Each run establishes the sign change by bracketing $\beta$ between two
enclosures of strictly opposite sign. The proof of the reversible criterion uses only a zero of $\beta$ at a positive
time; Lean proves both forms (Supplement S7.2).

For the spectral example, flux coordinates reduce the test to two scalars: a sign change of $\beta(\eta,\xi)$ is a sign
change of $\eta^\vartheta$, and at that moment $\operatorname{sign}\lambda(\eta) =
\operatorname{sign}\eta^\psi$, provided $B^\varphi \neq 0$, which every run certifies as a
domain guard on each step (Supplement S1.4). The reduction needs only
$V^\varphi \equiv 1$ and a diagonal metric, so it survives the pull-back to the coordinates a
spectral field is given in (Supplement S6); it is not formalised. No coil certificate uses a
$\lambda$ condition: each is a reversible or a conefield certificate (\S\ref{sec:conefield}), and
Lean proves the sign and zero equivalences between $\beta(\eta,\xi)$ and the scalar bracket of
Theorem~\ref{lem:coilcrit} that they check.

\subsection{Certification over parameter families}
\label{sec:family}
The parameter is made a state variable with zero dynamics. For the reversible coil system, augment
$Y = (R,Z,\eta_R,\eta_Z,\varepsilon)$ with
$\dot\varepsilon = 0$; slices of the augmented flow at fixed $\varepsilon$ are exactly
the single-parameter systems, and a validated enclosure of the augmented flow contains
every member trajectory.

Strict inequalities on an enclosure hold for every member it contains. The W7-X
reversing-symmetry results use the following two cases of this argument.

\begin{remark}[reversible criterion over a parameter box or an initial set]
\label{prop:sound32}
Let $\eta(0)$ be antisymmetric under the reversing symmetry and independent of $B$, and let
every field considered be exactly reversible under $\sigma$, $B(\sigma x)=-D\sigma\,B(x)$, with the fixed reference
curve $\sigma$-symmetric, so that $\xi(\sigma x)=D\sigma\,\xi(x)$. Assume the
domain guards of Theorem~\ref{thm:criterion} on all enclosed segments; exact
reversibility carries the $B_\varphi$ guard to their reflections.
\emph{(a) Parameter box.} If $s_0$ lies on the symmetry line and the integrator, started from
$\{(s_0,\eta(0))\} \times P$, produces enclosures of $\beta(\eta,\xi)$ of strictly opposite
sign on two accepted steps, then for every $\varepsilon \in P$ no $C^1$ radial-graph torus of the
field with parameter $\varepsilon$, relative to the single fixed reference curve, passes through
$s_0$ or any point of its orbit.
\emph{(b) Initial set.} If $X$ is a set of points of the symmetry line and the integrator,
started from $X \times \{\eta(0)\}$ (or from $X \times H$ with $H$ enclosing the admissible
tangent at every point of $X$), produces enclosures of $\beta(\eta,\xi)$ of strictly opposite
sign on two accepted steps, then for every $s_0 \in X$ no $C^1$ radial-graph torus passes through
$s_0$ or any point of its orbit.
No $\lambda$, and hence no $\eta^\psi$, hypothesis is required in either case.

\smallskip\noindent\emph{Justification.}
The enclosures contain the flow image of every initial point and every parameter, in
particular the member trajectory and transported tangent launched from each $s_0 \in X$ with
each $\varepsilon \in P$, and a strict inequality on a set holds at each of its elements. For
each member the two strict signs give a sign change of $\beta$ on the intervening window,
and the member is exactly reversible with $s_0$ on its symmetry
line and $\eta(0)$ admissible; that is the hypothesis of the reversible alternative of Theorem~\ref{thm:criterion}, whose conclusion holds for that member.
\end{remark}

Case (a) fixes the point and varies the field; case (b) fixes the field and varies the
initial point; neither implies the other. The current box of \S\ref{sec:worth} uses (a), and
the symmetry-line interval of \S\ref{sec:audit} uses (b). In (a) exact reversibility must
hold for every member, not only the nominal field.

\begin{remark}[conefield certificates over an initial box]
\label{prop:conebox}
Let $X$ be a box of initial points in the section $\varphi = 0$, bounded away from the
reference curve. Assume the domain hypotheses of Theorem~\ref{thm:conefield} on every
enclosed forward and backward segment, with $R>0$, one strict sign of $B_\varphi$
on every step's a-priori enclosure, and $b_0=|\xi_0|^2>0$ for every initial point.
Let the conefield runs started from $X$, with both tangent columns
started from $\partial_R$ and $\partial_Z$, produce enclosures whose two witness times give
$a_+ > 0$, $a_- < 0$ and $b_+a_- - b_-a_+ > 0$ when $a_\pm$, $b_\pm$ are formed in interval
arithmetic from the enclosed brackets and an interval containing the radial offset $\xi_0$
of every point of $X$. Then, given Theorem~\ref{thm:conefield}, no $C^1$ torus of the
radial-graph class passes through any point of $X$ or its orbit.

\smallskip\noindent\emph{Justification.}
The tangent
columns start from the constant vectors $\partial_R$ and $\partial_Z$, so the enclosure of
the run from $X$ contains, for every $s \in X$, the trajectory from $s$, both columns of its
fundamental matrix and hence the brackets $\beta(M(t)\partial_R,\xi)$ and
$\beta(M(t)\partial_Z,\xi)$ at every step. Only the initial offset
$\xi_0 = (R - R_a(0), Z - Z_a(0))$, which fixes $a_t$ and $b_t$, varies over $X$; the witness
forms $a_t$ and $b_t$ in interval arithmetic from an offset interval containing every point's
offset, so $a_{t_\pm}(s)$ and $b_{t_\pm}(s)$ lie in the emitted intervals for each $s$. The
strict signs and the positive lower bound on $b_+a_- - b_-a_+$ are properties of those
intervals, so the cone is empty at every $s \in X$, and Theorem~\ref{thm:conefield} applies
point by point.
\end{remark}

General parameter-box and covering statements are given in Supplement S7.6.

For a parameter box $P$, the set certified uniformly is
$\bigcap_{\varepsilon\in P} E_\varepsilon$, where $E_\varepsilon$ is the exclusion
set for the field with parameter $\varepsilon$. This intersection is over fields,
not over the initial points in a spatial box.

The computational difficulty lies in producing sufficiently narrow enclosures over a
non-trivial parameter box. The first-order
parameter dependence is carried as an exactly transported sensitivity against a fixed interval
that is never re-boxed (Supplement S2.3).

\section{The validated implementation and its audit}
\label{sec:implementation}
\subsection{Validated integration, ablation, and the CAPD audit}
\label{sec:integrator}

The integrator takes Lohner steps, with Taylor coefficients computed by jet arithmetic,
a Lagrange remainder on a Picard a-priori enclosure valid for the whole step, and a
QR-reorganised frame to control the wrapping effect. CAPD, an independent
validated-integration library, gave overlapping enclosures at every recorded step
of the four-dimensional analytic Case A test-field system, on integrable and
near-separatrix orbits, not on W7-X. Ablation attributed the reduction in enclosure
growth to the frame rather than Taylor order (Supplement S2.6).
Trajectory and coordinate-tangent enclosures can be reused when changing the reference
curve: only the reference-dependent witness algebra is recomputed. Supplement S1.2
and S5.1 give the axis rechecking procedure and its independent checks.
\subsection{A validated right-hand side for a coil field}
\label{sec:coilrhs}

Validated evaluation of the Biot--Savart field is the main new component and the principal
computational cost. A straight segment contributes
\[
 B=\frac{\mu_0 I}{4\pi}
 \frac{2(r_i+r_f)(\mathbf r_i\times\mathbf r_f)}
 {r_i r_f[(r_i+r_f)^2-L^2]},
\]
where $\mathbf r_i,\mathbf r_f$ point from its endpoints to the field point,
$r_i,r_f$ are their lengths and $L$ is the segment length. Interval power-series
arithmetic encloses each algebraic operation, including the square roots defining
the distances; outward rounding also encloses the geometry constants.
The sum over $4\,800$ to $6\,720$ total segments must be evaluated as an interval-valued truncated power series in
$\varphi$ to Taylor integration order 12--14, twice differentiated in $(R,Z)$ for the tangent flow, with every
operation outward-rounded. On one core through the arbitrary-precision path this is
${\sim}60$\,s per validated step, so a single certificate would take months. We
therefore wrote the segment sum as a CUDA kernel in interval-jet arithmetic with directed
rounding, with the geometry reorganised so that the expensive part is linear in the segment
data and the trigonometric series in $\varphi$ is shared across all segments. For the single-displacement reversible coil runs, elapsed time per accepted
step is $0.09$--$0.12$\,s on one RTX 5090 (Supplement S3.1), some $500$--$700$ times faster than the
arbitrary-precision path, and point runs using that first-order formulation of $3.7\times10^{4}$ to
$5.1\times10^{4}$ steps take about one to two hours. The rectangle certificate of \S\ref{sec:audit} requires
both tangent columns advanced in lockstep in each time direction. Its
$104\,829$ accepted steps count paired-column advances over both directions,
not single-displacement steps: its recorded direction elapsed
times sum to $8.00$ hours, excluding axis rechecks (Supplement Table~S13).
These are recorded run elapsed counters, including rejected attempts and overhead,
not kernel-only timings; the single-displacement rate is not a rate for this workload. At second order in the parameter a step costs $2.2$--$3.0$
times as much on the host path (\recid{M1}).

The GPU kernel is audited by an identity test: the same kernel source compiles
against an emulation backend on the host, and the two must agree \emph{bit for bit} on
every series coefficient. The kernel is also checked against the
arbitrary-precision ball path and against the analytic on-axis field of a circular loop.
An error shared by both implementations passes the identity test, so conversion
boundaries are checked separately against higher-precision ball arithmetic.
Supplement S3.2 records the defects found and the build-specific coverage, including
the earlier identity audit of the third-derivative path used by the second-order
parameter run. The enclosure implementation remains unverified formally.

\subsection{An independent certificate verifier}
\label{sec:verifier}

Each run emits the accepted step list, witness endpoint and a-priori enclosures,
transported frame and domain guards. An independent checker uses only the Python standard
library and exact rational interval arithmetic to check the finite criterion, sharing no
code with the generator. For conefield witnesses it recomputes the signs and determinant;
for the reversible criterion it verifies the strict sign change and its step bookkeeping. A separate
validated-axis checker recomputes the reference offsets and witness algebra (Supplement S5.1).

Every W7-X finite witness listed in Supplement S7.11 passes the appropriate checker.
As described in \S\ref{sec:scope}, the checker trusts the flow enclosures and does not
evaluate the magnetic field. The package's
\path{docs/certificate-format.md} records tests in which the released witnesses pass and
eleven tampered variants are rejected.

\section{Results}
\label{sec:w7xresults}

The principal result excludes radial-graph tori about the validated axis of the
distributed $70$-coil outward W7-X model through a nominal $10$\,nm $\times$ $10$\,nm
rectangle (\record{D7}). We then compare the symmetrised outward and standard models.

\begin{figure}[tb]
\centering
\includegraphics{fig/fig11_outward_section}
\caption{Where the certificates of the outward configuration sit in the section $\varphi=0$.
Grey dots are floating-point punctures traced on the distributed model, and the grey bands
mark the floating-point confinement boundary; both are context. The star marks the validated
axis of the distributed model \recid{D4}. The blue diamond marks the probe inside the $5/5$
chain, which is the point certificates' initial point
and the centre of the principal $10$\,nm $\times$ $10$\,nm rectangle \recid{D7} on the distributed model; the rectangle and the
symmetrised-model symmetry-line interval are far smaller than the symbol
(Figure~\ref{fig:zoom} zooms in). The yellow circles are the controls on the symmetrised
model \recid{D12}, which do not detect within the tested horizon.}
\label{fig:outwardsection}
\end{figure}

\subsection{Outward-shifted configuration: certificates at mid-radius}
\label{sec:audit}

\paragraph{Geometry of the target.} The rotational transform $\iota$ is the
mean number of poloidal turns per toroidal turn. We use the outward current choice, row H of \cite{Andreeva2002}, with the
current convention checked against \cite{Geiger2015,Davies2026}. This choice moves
the $\iota=1$ resonance into the plasma, producing a mid-radius $5/5$ resonant
island chain. Its O-point (the elliptic periodic point at an island centre) is at
$R=6.276843$\,m on $Z=0$, $\varphi=0$. Greene's residue
$\Res=(2-\operatorname{tr}M)/4$, for the area-preserving periodic return matrix $M$,
is $5.369\times10^{-2}$. The probe has relative depth $s=(\Delta R/w)^2=0.05$,
where $\Delta R$ is its offset from the O-point and $w=6.74$\,mm is the pendulum
half-width ($s=1$ at the separatrix). Floating-point surveys place it at about
$0.69\pm0.03$ of the confined outboard radius and find radial-graph sections in
all $40$ sampled planes. These diagnostics select the target but enter no enclosure.
Supplement S7.8 gives the current vector, survey and comparison with the standard
configuration's exterior island chain; Figure~\ref{fig:outwardsection} gives orientation.

For the distributed $70$-coil outward model, the symmetry-free conefield criterion
excludes every $C^1$ invariant torus that is a radial graph about the validated magnetic axis
through a nominal $10$\,nm $\times$ $10$\,nm rectangle centred at the probe
$R=6.278350162606$\,m, $Z=0$, $\varphi=0$ (\record{D7}).
Remark~\ref{prop:conebox} applies to the entire rectangle, with no exact-reversibility
assumption.
Figure~\ref{fig:zoom} locates the rectangle and shows its size.

\begin{figure}[tb]
\centering
\includegraphics{fig/fig_d7_zoom}
\caption{Where the principal certified rectangle \recid{D7} lies and how small it is: three
successive zooms in the section $\varphi=0$ of the distributed $70$-coil outward model.
(a) Floating-point punctures of field lines of that model, recorded once per field period:
survey lines seeded from the axis outward (grey) and lines seeded across the $5/5$ island
chain (dark); the star marks the validated axis and the box the region of panel (b).
(b) The central part of the outboard island about its floating-point O-point (cross), with
different scales on the two axes; the square marks the rectangle, which is far smaller than
the symbol, and the arrow points towards the validated axis. (c) The certified rectangle,
drawn to scale at its stated nominal size of $10$\,nm $\times$ $10$\,nm about its centre
$R_{\mathrm{c}}=6.278350162606$\,m, $Z=0$. The punctures are context and enter no enclosure;
no symmetrised-model data are drawn.}
\label{fig:zoom}
\end{figure}

One validated integration per time direction carries the complete initial-condition
rectangle (radial endpoints displayed rounded inwards to twelve decimal places)
\[
\begin{gathered}
R\in[\BoxRLo,\BoxRHi]\ {\rm m},\\
Z\in[\BoxZLo,\BoxZHi]\ {\rm m},\qquad \varphi=0,
\end{gathered}
\]
of nominal half-widths $\BoxHalfWidthR$ and $\BoxHalfWidthZ$\,m and area $\BoxArea$\,m$^2$, to a
horizon of approximately $\BoxHorizon$ transits. The final witness, formed against this model's validated axis, is
\[
\begin{array}{c|c|c}
 t_+\approx3.140\text{ transits}&t_-\approx-3.140\text{ transits}&\Delta=b_+a_- - b_-a_+\\
 a_+\in[1.075,1.257]&a_-\in[-1.258,-1.074]&\Delta>0.00827
\end{array}
\]
The exact-rational axis checker accepts these bounds over the whole rectangle. An admissible slope would obey
$\varsigma\le b_+/a_+$ and $\varsigma\ge b_-/a_-$, but the difference of these
bounds is $\Delta/(a_+a_-)<0$. The cone is therefore empty at every initial point,
and Theorem~\ref{thm:conefield} excludes radial-graph tori about the validated axis.
The independent checker also accepts the fitted-reference witness, with exact-rational
determinant lower bound at least $\BoxDeterminant$; the curves of Figure~\ref{fig:cone} illustrate
that intermediate reference, and only its two black bars come from the axis recheck.

\begin{figure}[tb]
\centering
\includegraphics{fig/fig13_cone_d7}
\caption{The cone of admissible slopes closing on the certified rectangle \recid{D7},
illustrated with the per-step enclosures against the fitted reference curve; against the
validated axis only the two witness steps are re-enclosed (black bars), and the axis
recheck verifies those two steps. Steps
with $a_t>0$ bound the slope from above by $b_t/a_t$ and steps with $a_t<0$ bound it from
below; the two directions of integration are drawn against $\lvert t\rvert$. (a) The
two bounds, with the slopes still admissible shaded blue. (b) The enclosures of $b_t/a_t$ over
the last $0.1$ transit, where the upper bound falls strictly below the lower one. The black
bars, drawn beside the horizon, are the quotient ranges formed from the axis recheck's
recorded enclosures of $a_\pm$ and $b_\pm$: $b_+/a_+$ (lower bar) and $b_-/a_-$ (upper bar).
The finite certificate is the exact-rational check of the two witness steps.}
\label{fig:cone}
\end{figure}

A half-width of $5$\,nm succeeds; at $10$\,nm, enclosure growth stops the run
at $3.10$ transits, before the cone empties. These trials measure the enclosure method,
and need not be monotone in the width; Supplement S7.11 reports the widths tried and their costs.

\paragraph{The validated axis.} An interval-Newton calculation encloses the
full-$2\pi$ return map and its derivative and proves a unique fixed point in the
recorded box (\record{D4}; Supplement S1.2 gives the box, Newton image and determinant).
Accepted-step enclosures cover the complete orbit in the coil-free domain, where the
filament field is analytic. This analytic reference curve satisfies the $C^1$ hypothesis of
Theorem~\ref{lem:coilcrit}. A standard-library checker verifies the interval inverse
and strict Newton inclusion; it trusts the return-map enclosures.

\paragraph{The point certificate, two ways.} Both routes of \S\ref{sec:reversor} certify the probe
$R = 6.278350162606$\,m, $Z = 0$, $\varphi = 0$. Under the conefield criterion on the
\emph{distributed} model the cone empties, with determinant enclosure
\[ [0.0172400, 0.0173565]. \]
The independent checker accepts its exact-rational lower bound, and the witness is also
accepted against the validated axis (\record{D5}). This is a certificate about the distributed model
itself, by Theorem~\ref{thm:conefield}. Under the reversible criterion on the
symmetrised model, whose field differs by $7\times10^{-9}$ relative at the probe, detection occurs at
$3.1283028$ transits and the checker accepts (\record{D8}). Both outward models
have $6720$ directed segments in total: all $6720$ have exact symmetry partners in
the symmetrised model, whereas $4716$ non-planar segments are exactly partnered
in the distributed file.

\paragraph{Enclosure representation.} The outward certificates use the split frame, which
applies the QR reorganisation separately to the state and tangent blocks, as the $C^r$-Lohner
algorithm \cite{WilczakZgliczynski2011} prescribes for the Jordan-like variational block
(\S S2.2). A Lohner step's
soundness does not depend on the frame: every accepted step satisfies the same validation
conditions, and the split frame only reduces enclosure growth.

\paragraph{Controls.} Three control probes on $Z = 0$, in the core, inboard and outboard at
$R = 6.0983716$, $5.8507716$ and $6.3320716$\,m, run on the symmetrised model with
the settings, reference curve and representation of the symmetrised point above. None meets the criterion within the
$4.382$-transit horizon (\record{D12}).
The controls check that the criterion does not fire everywhere against this reference curve. Figure~\ref{fig:outwardsection} locates the controls.

\paragraph{Certified symmetry-line interval.} On the symmetrised model, one
initial-condition-set integration strengthens the point statement to every initial point in
the set
\[
R\in[\SymRegionLo,\SymRegionHi]\ {\rm m},\qquad Z=0,\qquad \varphi=0.
\]
Its half-width is $\SymRegionHalfWidth$\,m and its total length is $\SymRegionLength$\,m. Every
point of it lies on the reversor's fixed line, so the reversible criterion's hypothesis holds exactly at
each of them, and the same antisymmetric initial tangent applies throughout. Detection
occurred at $\SymRegionTransit$ transits, the independent finite checker accepted, and the witness
signs remained strict against the model's own validated axis (\record{D10}).
The independent exact-rational \texttt{axiswitnesscheck.py} also accepts these two
brackets, taking the trajectory/tangent and propagated-axis enclosures as inputs;
it does not reproduce axis propagation.

The interval's $20$\,nm width is more than five orders of magnitude below the island half-width.
Strict finite witness margins persist under sufficiently small changes by continuity, within
the hypotheses of the criterion; the reversible criterion also requires preservation of exact reversibility
and its symmetry-line initial conditions. Neither this nor the open-map robustness results
of \cite{Stark1988} gives a quantitative macroscopic width for this three-dimensional flow.

\subsection{Standard configuration: a point in the island divertor}
\label{sec:w7x}
\label{sec:w7xstd}

On the symmetrised standard model, the reversible criterion excludes every $C^1$ invariant torus of the
radial-graph class through $R=6.2398244$\,m, $Z=0$, $\varphi=0$, and its orbit
(\record{D2}). The reference is a fixed fitted Fourier curve. The probe lies in the
$5/5$ island-divertor chain.

The configuration is the public, as-designed 50-coil non-planar set of the W7-X standard
configuration (MAKEGRID filament file distributed with FOCUSADD \cite{McGreivy2021,FOCUSADDrepo}; provenance and SHA-256 in the package's \texttt{docs/reproducibility.md}), each
coil at $1.62\times10^{6}$ ampere-turns (the file's $15$\,kA per turn over $108$ turns).

Only current ratios affect field lines, so the file's higher-field current (on-axis
$2.911$\,T against the nominal $2.5$\,T) changes nothing. From the filament file alone our
evaluation reproduces the axis position and core rotational transform (\S S7.8) and locates the
O-point of the $5/5$ island-divertor chain on the symmetry line at $R = 6.237141$\,m, with
Greene residue $\Res_{5/5} = 8.167\times10^{-2}$: a strongly driven chain, for which
the heuristic scaling $t^\ast \propto \Res^{-1/2}$, with $t^\ast$ the detection
time, suggests detection within a few transits (analytic-model evidence in
Supplement S7.7); it is not a rigorous time bound.

The probe lies inside the $5/5$ island on the $\varphi = 0$ symmetry line, at
$R = 6.2398244$\,m, $Z = 0$, which is $2.68$\,mm outboard of the O-point. A floating-point
estimate of the island half-width, $27$ to $33$\,mm, puts its relative depth at
$s \approx 0.007$ to $0.010$ (the package's \texttt{docs/certificate-stacks.md}). The reversible criterion of Theorem~\ref{lem:coilcrit} applies relative to the fitted Fourier curve. The distributed standard file is reversible only to $10^{-14}$ relative in
field, so the certificate is computed on its symmetrised model (\S\ref{sec:reversor}), whose
field differs from the distributed model by about $10^{-17}$ relative.
This model-to-model difference is distinct from the distributed field's reversibility defect. There the reversible criterion inequalities hold at $2.1547107$ transits and the independent checker accepts
(Figure~\ref{fig:criterion}). The bracket enclosures at steps $36\,743$ and
$36\,744$ are $[-3.0988,-2.7488]\times10^{-5}$ and
$[3.1936,6.6948]\times10^{-6}$, respectively.

\begin{figure}[tb]
\centering
\includegraphics{fig/fig1_criterion}
\caption{The standard point certificate: the section bracket of
\eqref{eq:coilbeta} changes sign at detection. The blue bars in the inset are the validated
enclosures at the two witness steps on the
symmetrised model; the red RK4 trace on the distributed file is floating-point context.}
\label{fig:criterion}
\end{figure}

\subsection{The coil-current box}
\label{sec:worth}

The standard point exclusion extends to a five-current box of nominal relative half-width
$10^{-8}$ on the symmetrised model (\record{D3}), by Remark~\ref{prop:sound32}(a).
Every member uses the same probe and fixed fitted reference curve as the point certificate.

Each non-planar coil type receives an independent current
multiplier. The certified endpoints are the exact recorded binary64 values; an inward-rounded
decimal interval is $[0.999999990000001,1.000000009999999]$ for each of the five types.
The second-order parameter-expansion run reaches the witness at $2.154708$ transits with $45\,752$ accepted
steps and an accepted exact-rational finite replay. Every $\sigma$-pair shares a coil type,
so exact reversibility holds throughout the box. Supplement S2.4 describes the second-order
protocol, including its current-Hessian terms, and the widths tried.

Current multipliers by coil type preserve five-fold periodicity
and stellarator symmetry. They therefore cannot represent the $m=1$, $n=1$ error field (one poloidal and one toroidal oscillation)
produced by coil-position errors and corrected by W7-X's trim coils. The common-scaling
direction, $B\mapsto cB$, leaves field lines unchanged; the four directions transverse to common scaling in the five-dimensional
current space change current ratios and control the useful box width. The certificate does not show that the structure at the probe
is the same $5/5$ island chain throughout the box.

\paragraph{Engineering limitation.} Coil tolerances are a major engineering concern \cite{Strykowsky2009}, assessed through
measurement \cite{Pedersen2016} and sampling \cite{Davies2026}. The certified family is
restricted and uncalibrated: the roughly $10^{-5}$ measurement in \cite{Pedersen2016} concerns
one resonant error-field component, and comparing it with these five current multipliers
would require a calibrated current-to-error-field map. Wider runs that failed reflect
enclosure growth (Supplement S2.4 and S7.4).

\paragraph{Secondary spectral-field example.} The model problem of \cite{KMM2023} is reproduced in Supplement S6.
The reduced Tore Supra ergodic-divertor model certifies a current interval of $\pm4\%$
(\record{D1}, eight parameter subintervals). The independent checker accepts all eight parameter subintervals and
their exact-rational coverage of the requested interval.

\section{Discussion and limitations}
\label{sec:limits}\label{sec:nottheorem}\label{sec:outlookA}

\paragraph{Model.} Every W7-X certificate concerns a specified vacuum filament model and does not
incorporate plasma response or coil-placement uncertainty. On the standard configuration
only the symmetrised model is certified; no symmetry-free certificate on the distributed
standard file is established here, and repeating the standard-configuration point on the
$70$-coil file would be a check of dependence on the coil-data representation. An equilibrium for row H's currents
from a code that can represent islands, such as SPEC \cite{Qu2021}, would place the certified
region next to an independent account of the same chain; a VMEC solution, which assumes
nested surfaces, can serve only as a nested-surface control.

\paragraph{Size and cost.} The W7-X sets are far smaller than the millimetre-scale islands.
At the present cost of about eight GPU-hours per $10^{-16}$\,m$^2$, tiling cannot reach a
physically informative scale: a square micrometre would take some $10^{5}$ GPU-hours.
Widening the certified region therefore needs tighter enclosures.

\paragraph{Torus class.} A rigorous full-field twist or definite-shear certificate, together
with the invariant-domain and section hypotheses required to apply Birkhoff's graph theorem, would make the
conditional extension in Supplement S7.1 available for the coil field and upgrade the excluded
class from radial graphs to all tori homotopic to a constant-radius coordinate torus.
These additional hypotheses are not established here, and no certificate uses this extension. The existence side, a
posteriori KAM for invariant tori of the same coil fields, is the subject of separate work.

\paragraph{Formal verification.} End-to-end verification would need verified interval
arithmetic, a verified interval-jet Biot--Savart evaluation and a verified Lohner step with
proved Taylor remainders, at the scale of Immler's Isabelle/HOL verification
\cite{Immler2018} of the integrator for Tucker's Lorenz proof \cite{Tucker2002}.

\section{Conclusions}
\label{sec:conclusions}

A finite converse-KAM certificate can be computed directly from realistic stellarator coil
data. On the distributed outward-shifted W7-X model, the conefield certificate excludes
$C^1$ radial-graph tori about the validated axis from a nominal $10$\,nm $\times$ $10$\,nm
rectangle inside the mid-radius $5/5$ island chain (\BoxRecord), without a reversing-symmetry
hypothesis. The symmetrised outward model supplies a complementary $20$\,nm interval
excluding graphs defined relative to its own axis; on the symmetrised standard model, a point and a restricted five-current box are
certified about a fixed fitted curve; and the reduced spectral model supplies a separate
$\pm4\%$ current query. Each conclusion rests on three separately checkable layers: validated
enclosures from audited code, an independent exact-rational check of the finite inequalities,
and a mathematical criterion: the conefield implication proved above combined with
Lean-verified finite algebra, or the Lean-verified abstract general-point or reversible implication.

\section*{Acknowledgments}

The author thanks Robert MacKay, David Mart\'inez-del-R\'io and Nikos Kallinikos for
discussion and feedback.

\section*{Use of AI tools}

The author used AI language-model systems throughout the work, including code, exposition and
mathematical derivations, and retains sole responsibility for all claims. The verification
scope of every result is stated in the text; no AI system is an author.

\section*{Conflicts of interest}

The author declares no conflicts of interest.

\section*{ORCID iDs}

Aapo Lipponen \url{https://orcid.org/0009-0009-4613-2969}

\section*{Data and code availability}
\label{sec:repro}

Every number in this paper is tied to fixed input data and scripted checks. Tables and figures
cite stable data records (\recid{D1}--\recid{D12}, \recid{M1}, \recid{V1}; contents in
Table~S7), and the release manifest maps each record to its files, roles, sizes and SHA-256
digests. The package's \texttt{docs/reproducibility.md} describes its contents: source, coil files with
provenance, toolchain versions, verification gates, the independent verifier, the Lean
development and a minimal reproduction. The complete package, including every certificate
file, the manifests, the checker, the Lean sources and the coil files, is archived on Zenodo
at \url{https://doi.org/10.5281/zenodo.24369283}, so that readers and referees can re-check the
certificates. The two W7-X coil files are third-party data, used unchanged at pinned upstream
commits: the $70$-coil file from Proxima Fusion's VMEC++ test data \cite{VMECppTests} (MIT licence)
and the $50$-coil standard-configuration file from FOCUSADD \cite{McGreivy2021,FOCUSADDrepo}
(BSD-3-Clause licence); both carry the same as-designed filament geometry, and the package
reproduces their licence notices.

\clearpage
\includepdf[pages=-]{supplement.pdf}
\end{document}